\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[paper=a4paper,margin=27.5mm,includeheadfoot]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,62,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Incomparable division subspaces for shifts on Banach spaces of analytic functions},pdfauthor={Jianuo Xu}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\D}{\mathbb{D}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\ca}{\mathcal C_a}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:}\nolinkurl{#1}}}
\begin{document}
\title[Incomparable division subspaces]{Incomparable division subspaces for shifts on
Banach spaces of analytic functions}
\author{Jianuo Xu}
\date{December 26, 2026}
\begin{abstract}
We study the family of solutions to Esterle's division problem for
Banach spaces of analytic functions on the unit disc. We construct a
norm-continuous Cantor family of normalized zero-free functions such
that no member belongs to the closed commutant orbit of any other
member. Both the polynomial and the commutant orbits, after norm
closure, admit division at every interior zero. The larger spaces
are hyperinvariant. On all of them the norms of point evaluations
can be made uniformly small on a prescribed compact subset of the
disc, while the spaces avoid a prescribed norm-compact set missing
zero. We also construct a strictly decreasing sequence of such
hyperinvariant subspaces with zero intersection. The proof uses
convex minimization with a slope bound and a projection penalty
that separates two nearby orbits.
\end{abstract}
\maketitle

\section{Introduction}

Let $E$ be a nonzero complex Banach space continuously and linearly
embedded in $\Hol(\D)$, where $\D=\{z\in\C:|z|<1\}$ and convergence
in $\Hol(\D)$ means uniform convergence on compact sets. We call
$E$ \emph{admissible} if the two operators
\[
 Sf(z)=zf(z),\qquad Bf(z)=\frac{f(z)-f(0)}{z},\qquad Bf(0)=f'(0)
\]
are bounded on $E$ and both spectral radii equal one.
Esterle \cite[\S\S1,3]{E} asked whether every such $E$ contains a
nonzero proper norm-closed linear subspace $M$ with $SM\subseteq M$
and the \emph{division property}
\begin{equation}\label{eq:division}
 a\in\D,\quad f\in M,\quad f(a)=0
 \quad\Longrightarrow\quad f/(z-a)\in M .
\end{equation}
The quotient takes the value $f'(a)$ at $a$. The existence question
has an affirmative answer \cite[Corollary~25]{Xnew}. Here we ask
how widely the solutions can vary, both in their inclusion relations
and in the values of their unit vectors on compact sets.

For a bounded forward shift on an analytic Banach space $X$, denote
the closed polynomial orbit by
\[
 [v]_X=\cl{\{pv:p\in\C[z]\}}^{\,X}
      =\cl{\operatorname{span}\{S^n v:n\geq0\}}^{\,X}.
\]
We call $v$ \emph{cyclic} if $[v]_X=X$, and \emph{zero-free} if
$v(z)\ne0$ for all $z\in\D$. We use the commutant and its orbits
on the fixed ambient space $E$,
\[
 \mathcal A=\{T\in\mathcal L(E):TS=ST\},\qquad
 C(v)=\cl{\{Tv:T\in\mathcal A\}}^{\,E}.
\]
Here $\mathcal L(E)$ consists of bounded complex-linear operators.
A subspace invariant under every member of $\mathcal A$ is
\emph{hyperinvariant} for $S$. Clearly $[v]_E\subseteq C(v)$, and
$C(v)$ is hyperinvariant. All subspace closures below are norm
closures. Write $\Omega=\{0,1\}^{\mathbb N}$ with its product topology.

\begin{thm}\label{thm:cantor}
Let $E$ be admissible. Let $A$ be a closed hyperinvariant subspace
containing a zero-free function, for example $A=E$. Fix compact
sets $K\subset\D$ and $L\subset E\setminus\{0\}$, and let
$\varepsilon>0$. There is a norm-continuous map
$\alpha\mapsto v_\alpha$ from $\Omega$ into $A$ with the following
properties.
\begin{enumerate}
\item Each $v_\alpha$ is zero-free and $v_\alpha(0)=1$. Both orbit spaces in
\[
       \{0\}\ne [v_\alpha]_E\subseteq C(v_\alpha)\subsetneq A
\]
are closed, invariant under $S$, and have the division property.
\item For every $\alpha$,
\[
 C(v_\alpha)\cap L=\varnothing,\qquad
 |x(z)|\leq\varepsilon\norm{x}
 \quad(x\in C(v_\alpha),\ z\in K).
\]
\item If $\alpha\ne\beta$, then $v_\alpha\notin C(v_\beta)$.
\end{enumerate}
\end{thm}

In particular, choose \emph{any} subspaces $M_\alpha$ satisfying
$[v_\alpha]_E\subseteq M_\alpha\subseteq C(v_\alpha)$.
If $\alpha\ne\beta$, then $M_\alpha\not\subseteq M_\beta$,
as witnessed by $v_\alpha$. Both endpoint families therefore give
continuum many pairwise incomparable solutions. Continuity in the
theorem concerns the generators. We make no assertion about gap
continuity or about division in arbitrary intermediate spaces.
Choosing $L$ to be the unit sphere of a finite-dimensional subspace
forces every $C(v_\alpha)$ to intersect that subspace only at zero.

\begin{thm}\label{thm:chain}
For $E$ and $A$ as above there are zero-free $v_n\in A$ with
\[
 A\supsetneq C(v_0)\supsetneq C(v_1)\supsetneq\cdots,\qquad
 \bigcap_{n\geq0}C(v_n)=\{0\}.
\]
Each $C(v_n)$ is a nonzero hyperinvariant subspace with the division
property. The norms of the point evaluations on $C(v_n)$ tend to zero
locally uniformly on $\D$.
\end{thm}

We include two simpler statements that explain the connection with
the original question. The first follows at once from
Theorem~\ref{thm:cantor} with $L=\{f\}$. We also prove it directly
using only polynomial orbits.

\begin{thm}\label{thm:division}
Every admissible $E$ has a nonzero proper closed $S$-invariant
subspace with the division property. For each $0\ne f\in E$ one
can take this subspace to be $[v]_E$ with $v$ zero-free and
$f\notin[v]_E$.
\end{thm}

\begin{thm}\label{thm:forward}
Let $X$ be a complex Banach space continuously and linearly embedded
in $\Hol(\D)$, with bounded $S$ and at least one zero-free function.
For each $0\ne f\in X$ there exists a zero-free $v\in X$ with
$f\notin[v]_X$.
\end{thm}

\subsection*{Prior work}
Esterle and Volberg \cite[\S6, Problem~3, p.~218]{EV} asked for
a nontrivial invariant subspace with empty common zero set and
index one in weighted Hardy spaces, and singled out the case of
a single generator. For a nonzero closed invariant subspace $M$
of an admissible space, the index is $\dim(M/zM)$. Having index one
and no common zero is equivalent to \eqref{eq:division}
\cite[Corollary~3.5]{E}. The absence of common zeros alone need
not suffice \cite[\S4]{E}. A zero-free noncyclic function does
suffice \cite[Proposition~3.3 and \S4]{E}. The generating span here
includes the zeroth power. In particular, when polynomials are
not dense their closure already gives one solution.

The representation theorems in \cite[Theorem~5.8 and
Proposition~6.2]{EV} link weighted Hardy spaces to bilateral
translation. Version 2 of \cite[\S6]{X} used that link to obtain
the index-one conclusion. The Lean statement of that corollary
takes the representation theorem as an explicit input
\cite[\S8]{X}. Related extensions by negative frequencies for
general Banach spaces appear in \cite[Proposition~7.5 and
Theorem~8.5]{E}. No representation theorem is used here.

There is also an older route to the qualitative existence of a
zero-free noncyclic vector, as observed in \cite[\S9]{Xnew}.
It uses the proof of Atzmon, Godefroy and Kalton
\cite[Theorem~1 and Remarks~1(1)]{AGK}, following \cite{AG}.
Given a zero-free $w$, work on the realification of the separable
space $[w]_X$ with the real algebra of all complex polynomials in $S$.
The closed set consisting of zero and the zero-free vectors is
proper, since it omits $(1-2z)w$. It is preserved by the exponential
of every operator in this algebra, which acts as multiplication by
the exponential of a polynomial. The proof on p.~102 of \cite{AGK}
selects a nonzero vector of this set whose algebra orbit is annihilated
by a nonzero real functional. That orbit is complex linear. Its closure
is proper in $[w]_X$, hence in $X$.

Version 3 of the bilateral shift paper \cite[\S9]{Xnew} gives a
direct variational proof. Its Theorem~24 gives a factor-three
distance estimate for normalized targets having an interior zero
and describes the relative boundary of the normalized zero-free set.
Corollary~25 answers Esterle's question even with no restriction on
$r(S)$ and only $r(B)\leq1$. Theorem~27 gives a hyperinvariant
division subspace of the form $\cl{E\cap vH^\infty(\D)}^{\,E}$.
The estimate in Section~\ref{sec:separation} below is a variant
with a freely chosen normalization point and target. It is included
to give a self-contained proof of Theorems~\ref{thm:division}
and~\ref{thm:forward}.

Our use of the smaller orbit $C(v)$ is important. It consists of
limits of products by multipliers acting on all of $E$, and satisfies
\[
 w\in C(v)\quad\Longrightarrow\quad C(w)\subseteq C(v).
\]
We vary the convex objective in the selection argument. A single
point evaluation controls a whole orbit on compact sets after finite
iteration. A distance augmented by a projected norm separates
two nearby descendants when the zero-free set has no relative
interior in the relevant slices. An interior ball instead gives
control of boundary factors. These are the two alternatives in the
proof of Theorem~\ref{thm:cantor}.

The compact estimate can equivalently be stated for the majorization
function of Aleman, Richter and Sundberg \cite[pp.~139--140]{ARS},
\[
     k_M(z)=\norm{\delta_z|_M}/\norm{\delta_z}.
\]
Indeed, $\norm{\delta_z}$ is locally bounded and at least $1/\norm1$.
Incomparability by itself is elementary for the kernels of distinct
evaluations. Those kernels fail division. For Bergman spaces with
rapidly decreasing radial weights, Borichev, Hedenmalm and Volberg
\cite[Theorems~2.1 and 2.3]{BHV} control the reciprocal of a generator
and obtain a sequence of zero-free generators whose first $n$ closed
orbits jointly generate a subspace of index $n$. In particular the
individual orbits in that example are pairwise incomparable. Any
containment would allow a generator to be dropped, whereas the
images of the generators span the quotient by the shifted subspace.
For weighted coefficient spaces, Hedayatian \cite[p.~433]{H}
asked about zero-free noncyclic vectors. We discuss that question
in Section~\ref{sec:consequences}.

\section{Separation by a zero-free generator}\label{sec:separation}

We give the metric argument for the form of Ekeland's variational
principle used here \cite[Theorem~1.1]{Ek}.

\begin{lem}\label{lem:metric}
Let $(Y,d)$ be a nonempty complete metric space and let
$F:Y\to[0,\infty)$ be continuous. For each $x_0\in Y$ and $c>0$
there exists $v\in Y$ with
\begin{equation}\label{eq:ek}
 F(v)+c d(v,x_0)\leq F(x_0),\qquad F(v)\leq F(w)+c d(w,v)\quad(w\in Y).
\end{equation}
\end{lem}

\begin{proof}
Put $A(x)=\{y\in Y:F(y)+c d(y,x)\leq F(x)\}$.
Each $A(x)$ is closed and contains $x$. The triangle inequality gives
$A(y)\subseteq A(x)$ whenever $y\in A(x)$. Starting with $x_0$,
choose $x_{n+1}\in A(x_n)$ such that
\[
 2F(x_{n+1})\leq F(x_n)+\inf_{y\in A(x_n)}F(y).
\]
If the infimum equals $F(x_n)$, take $x_{n+1}=x_n$. Otherwise the
right side divided by two is strictly above the infimum.
As $\sum_{n\geq0}d(x_{n+1},x_n)\leq F(x_0)/c$, the sequence converges
to some $v\in Y$. Closedness and nesting give $v\in A(x_n)$ for all
$n$. For every $w\in A(v)$ we have $w\in A(x_n)$, so passage to the
limit in $2F(x_{n+1})\leq F(x_n)+F(w)$ gives $F(v)\leq F(w)$.
Thus $A(v)=\{v\}$. Together with $v\in A(x_0)$ this proves \eqref{eq:ek}.
\end{proof}

Let $X$ be as in Theorem~\ref{thm:forward}. For $a\in\D$ write
\[
 \ca=\{w\in X:w(a)=1,\ w(z)\ne0\text{ for all }z\in\D\}.
\]
Dividing a zero-free function by its value at $a$ shows that
$\ca$ is nonempty. It is norm closed by Hurwitz's theorem.
Indeed, if $w_n\in\ca$ converges in $X$ to $w$, then $w(a)=1$ and
$w_n\to w$ locally uniformly. Around any putative zero $b$ of $w$
one can choose a small closed disc inside $\D$ on whose boundary
$|w|$ has a positive minimum $m$. Eventually $|w_n|\geq m/2$ there.
The maximum modulus principle for $1/w_n$ gives $|w_n(b)|\geq m/2$,
a contradiction.

\begin{prop}\label{prop:separation}
For every $a\in\D$ and $g\in X$ there is $v\in\ca$ such that
\begin{equation}\label{eq:quant}
 \norm{v-g}\leq 3\norm{u-g}
 \qquad\bigl(u\in[v]_X,\ u(a)=1\bigr).
\end{equation}
In particular, if $g(a)=1$ and $g$ has a zero in $\D$, then
$g\notin[v]_X$.
\end{prop}

\begin{proof}
Apply Lemma~\ref{lem:metric} on $\ca$ with $F(w)=\norm{w-g}$, $c=1/2$ and any starting point.
For the resulting $v$, let $h=pv$ where $p\in\C[z]$ and $p(a)=0$.
Choose $0<t\leq1$ so that $t\max_{|z|\leq1}|p(z)|<1$.
Then $v+th=(1+tp)v$ belongs to $\ca$. By \eqref{eq:ek},
\begin{align*}
 \norm{v-g}
 &\leq \norm{v+th-g}+\tfrac12 t\norm h\\
 &\leq (1-t)\norm{v-g}+t\norm{v+h-g}+\tfrac12 t\norm h .
\end{align*}
Subtracting $(1-t)\norm{v-g}$ and dividing by $t$ gives
\begin{equation}\label{eq:step}
 \norm{v-g}\leq\norm{v+h-g}+\tfrac12\norm h .
\end{equation}
Only the short step had to stay in $\ca$. The permissible $t$
can depend on $p$ and disappears before any passage to a limit.

Now take $u\in[v]_X$ with $u(a)=1$. Choose polynomials $q_j$
with $q_jv\to u$ in $X$. Continuity of evaluation gives
$q_j(a)\to1$. Thus $h_j=(q_j-q_j(a))v\to u-v$.
Applying \eqref{eq:step} to $h_j$ and passing to the limit yields
\[
 \norm{v-g}\leq\norm{u-g}+\tfrac12\norm{u-v}
 \leq\tfrac32\norm{u-g}+\tfrac12\norm{v-g}.
\]
This proves \eqref{eq:quant}. If $g(a)=1$ and $g$ has a zero,
taking $u=g$ in \eqref{eq:quant} would force $v=g$, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forward}]
Given $f\ne0$, choose $a\in\D$ with $f(a)\ne0$ and any $b\in\D$
different from $a$. The function
\[
              g(z)=\frac{(z-b)f(z)}{(a-b)f(a)}
\]
lies in $X$, satisfies $g(a)=1$ and vanishes at $b$.
Proposition~\ref{prop:separation} gives $v\in\ca$ with $g\notin[v]_X$.
Since $S$ is bounded, $[v]_X$ is invariant under $S$.
Membership of $f$ would imply membership of $g$.
\end{proof}

\section{Division in the closed orbit}\label{sec:division}

We recall the requisite facts about the two shifts, including
the equivalence of the spectral conventions in the abstract,
introduction and Definition~3.1 of \cite{E} for nonzero spaces
of holomorphic functions. See also \cite[Proposition~3.2]{E}.

\begin{lem}\label{lem:ambient}
Suppose $E$ is a nonzero Banach space of holomorphic functions
on $\D$ on which $S$ and $B$ are bounded, with $r(S),r(B)\leq 1$.
Then $E$ contains all polynomials, embeds continuously into
$\Hol(\D)$ and $\sigma(S)=\sigma(B)=\cl{\D}$.
For each $\lambda\in\D$ the bounded operator
$D_\lambda=(I-\lambda B)^{-1}B$ satisfies
\begin{equation}\label{eq:dq}
 D_\lambda h(z)=\frac{h(z)-h(\lambda)}{z-\lambda}\quad(z\ne\lambda),
 \qquad D_\lambda h(\lambda)=h'(\lambda).
\end{equation}
\end{lem}

\begin{proof}
A nonzero element of $E$ has finite order of vanishing at zero.
Applying $B$ that many times gives $k\in E$ with $k(0)\ne0$.
Since $(I-SB)k=k(0)1$, we have $1\in E$. Invariance under $S$
gives all polynomials. The same identity shows that evaluation at
zero is bounded.

The series $\sum_{n\geq0}\lambda^n B^n$ converges in operator norm,
uniformly on compact subsets of $\D$, by the spectral radius formula.
For $y=D_\lambda h$ we have $y=B(h+\lambda y)$ and hence
\[
 (z-\lambda)y(z)=h(z)-h(0)-\lambda y(0).
\]
Setting $z=\lambda$ identifies the subtracted constant as
$h(\lambda)$. Differentiating at $\lambda$ now gives \eqref{eq:dq}.
The identity $h(\lambda)=h(0)+\lambda(D_\lambda h)(0)$ proves
local uniform boundedness of evaluations and the claimed continuity.
In particular $h\mapsto (B^nh)(0)$ is the continuous $n$th Taylor
coefficient functional.

For $|\lambda|<1$, the range of $S-\lambda I$ lies in the kernel
of the nonzero evaluation at $\lambda$. Also
$(I-\lambda S)^{-1}1$ is the function $1/(1-\lambda z)$,
which is an eigenvector of $B$ with eigenvalue $\lambda$.
Closedness of the spectra and the radius bounds give the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:division}]
By Lemma~\ref{lem:ambient}, the constant $1$ belongs to $E$.
For any prescribed $f\ne0$, Theorem~\ref{thm:forward} now gives
a zero-free $v$ with $f\notin M=[v]_E$.
This closed subspace contains $v$, is proper, and is invariant under
$S$. To prove division, let $h\in M$ and $\lambda\in\D$ satisfy
$h(\lambda)=0$. Choose polynomials $q_j$ with $q_jv\to h$ in $E$.
Since $v(\lambda)\ne0$, we have $q_j(\lambda)\to0$. Consequently
\[
 (q_j-q_j(\lambda))v\longrightarrow h,\qquad
 D_\lambda\big((q_j-q_j(\lambda))v\big)(z)
       =\frac{q_j(z)-q_j(\lambda)}{z-\lambda}\,v(z).
\]
The last expression is a polynomial multiple of $v$.
Boundedness of $D_\lambda$ gives $D_\lambda h\in M$, and
\eqref{eq:dq} supplies the quotient with its removable value.
\end{proof}

\section{Selection in a commutant orbit}\label{sec:selection}

We work in an admissible space $E$. The algebra $\mathcal A$ always
refers to operators on $E$, even when we minimize in a proper subspace.

\begin{lem}\label{lem:comm}
Every $T\in\mathcal A$ acts as multiplication by $m=T1$, where
$|m(z)|\leq\norm T$ on $\D$. For $a\in\D$,
\[
               D_a(T-m(a)I)\in\mathcal A .
\]
If $v$ is zero-free, then $C(v)$ has the division property.
\end{lem}

\begin{proof}
By Lemma~\ref{lem:ambient}, $\ker\delta_a=(S-aI)E$, where
$\delta_a x=x(a)$. Thus $T$ maps $\ker\delta_a$ into itself.
Applying $T$ to $x-x(a)1$ yields $(Tx)(a)=m(a)x(a)$.
Since $\delta_a\ne0$, the identity $\delta_a T=m(a)\delta_a$ gives
the bound. The bounded operator $D_a(T-m(a)I)$ multiplies by
$(m(z)-m(a))/(z-a)$, with its analytic extension, so it commutes
with $S$.

The bounded map
\[
         x\longmapsto D_a\bigl(x-x(a)v/v(a)\bigr)
\]
therefore sends $Tv$ to $D_a(T-m(a)I)v\in\mathcal A v$.
It preserves the closure $C(v)$ and agrees with division on
$C(v)\cap\ker\delta_a$. This proves the assertion.
\end{proof}

In particular $C(v)\subseteq\cl{E\cap vH^\infty(\D)}^{\,E}$.
We do not require equality. The implication
$w\in C(v)\Rightarrow C(w)\subseteq C(v)$ follows from
hyperinvariance of $C(v)$, since $\mathcal A$ is an algebra and
its members are continuous.

Write $F_a(A)=A\cap\ca$ for the normalized zero-free elements of a
closed hyperinvariant subspace $A$. Whenever $A$ contains a zero-free
function, $F_a(A)$ is nonempty for every $a\in\D$.

\begin{lem}\label{lem:choose}
Let $u\in F_a(A)$, $c>0$, and let $J:E\to[0,\infty)$ be continuous
and convex. There is $v\in F_a(A)$ with
\begin{align}
 J(v)+c\norm{v-u}&\leq J(u),\label{eq:start}\\
 J(v)&\leq J(y)+c\norm{y-v}
     \qquad (y\in C(v),\ y(a)=1).\label{eq:orbit}
\end{align}
\end{lem}

\begin{proof}
Apply Lemma~\ref{lem:metric} to $J$ on the closed set $F_a(A)$,
starting at $u$. This gives \eqref{eq:start} and the slope bound
for all competitors in $F_a(A)$. Suppose $h=Tv$, $T\in\mathcal A$,
and $h(a)=0$. By Lemma~\ref{lem:comm}, $v+th\in F_a(A)$ for
$t=1/(1+\norm T)$, since $|t h(z)|<|v(z)|$ on $\D$. Thus
\[
 J(v)\leq J(v+th)+ct\norm h
       \leq (1-t)J(v)+tJ(v+h)+ct\norm h.
\]
Cancel $t$ to obtain \eqref{eq:orbit} for $y=v+h$. For general $y$
as in \eqref{eq:orbit}, choose $x_j\in\mathcal A v$ tending to $y$.
The vectors $h_j=x_j-x_j(a)v$ belong to $\mathcal A v$ and tend
to $y-v$. Pass to the limit in the inequality for $v+h_j$.
\end{proof}

\section{Small evaluations and descending chains}\label{sec:small}

\begin{prop}\label{prop:small}
Under the assumptions of Theorem~\ref{thm:cantor} there exists a
zero-free $v\in A$ such that $C(v)\subsetneq A$, $C(v)\cap L$
is empty, and
\[
            |x(z)|\leq\varepsilon\norm x
            \quad(z\in K,\ x\in C(v)).
\]
\end{prop}

\begin{proof}
First fix $b\in\D$. Choose $a\in\D$ distinct from $b$, and take any
$u\in F_a(A)$. Use Lemma~\ref{lem:choose} with
\[
 J(x)=|x(b)|,\qquad c=\frac{\varepsilon|b-a|}{1+\norm S+|a|}.
\]
For the selected $v$ and any $h\in C(v)$ with $h(a)=0$, we claim
\begin{equation}\label{eq:kernel}
                     |h(b)|\leq c\norm h .
\end{equation}
Indeed, if $h(b)\ne0$, apply \eqref{eq:orbit} to
$y=v-v(b)h/h(b)$. It satisfies $y(a)=1$ and $y(b)=0$, so
$|v(b)|\leq c|v(b)|\norm h/|h(b)|$. Since $v$ is zero-free this
proves \eqref{eq:kernel}. The case $h(b)=0$ is immediate.
Now apply \eqref{eq:kernel} to $h=(S-aI)x$ for arbitrary $x\in C(v)$.
We obtain
\[
 |b-a|\,|x(b)|\leq c(\norm S+|a|)\norm x
       \leq\varepsilon|b-a|\norm x .
\]
This proves the required estimate at one point. Repeating the
argument inside the last closed commutant orbit at each step gives
any finite set of estimates, with any positive tolerances. Each
previous estimate persists under restriction to a smaller orbit.

For compact $K$ the map $z\mapsto\delta_z$ is norm continuous on $K$.
Indeed, for $a,z\in K$,
\[
 \norm{\delta_z-\delta_a}
 \leq |z-a|\sup_{\zeta\in K}\norm{\delta_\zeta}\,\norm{D_a}
\]
by \eqref{eq:dq}. Finitely many points of $K$ therefore suffice for
the estimate with tolerance $\varepsilon/2$, which gives the desired
bound on all of $K$. If $K$ is empty no such tests are needed.

Choose a nonzero $w\in A$. The open sets
\[
       \{x\in E: |x(b)|>\eta\norm x\},\qquad b\in\D,\quad\eta>0,
\]
cover the compact set $L\cup\{w\}$ because evaluations separate
vectors. Add to the finite list the tests $(b,\eta)$ from a finite
subcover. The final orbit misses $L$ and omits $w$, so its inclusion
in $A$ is strict.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
Starting with $A$, apply Proposition~\ref{prop:small} successively
inside the preceding orbit with $L=\varnothing$,
$\varepsilon_n=1/(n+1)$ and $K_n=\{|z|\leq1-\varepsilon_n\}$,
for $n\geq0$. Lemma~\ref{lem:comm} gives division at every step.
Each compact subset of $\D$ is eventually contained in $K_n$.
If $x$ belongs to every orbit, then $|x(z)|\leq\varepsilon_n\norm x$
eventually at each $z\in\D$. Hence $x=0$.
\end{proof}

\section{Incomparable orbits}\label{sec:incomparable}

We now construct a Cantor family inside any closed hyperinvariant
subspace $Y$ containing a zero-free vector. Write $F=F_0(Y)$.
This is a nonempty closed set. The distinction below concerns the
relative topology in each generator's \emph{own} orbit.

\subsection*{An interior point}
Suppose some $u\in F$ and $\rho>0$ have the following property
\begin{equation}\label{eq:interior}
 x\in C(u),\quad x(0)=1,\quad \norm{x-u}<\rho
 \quad\Longrightarrow\quad x\in F .
\end{equation}
If $h\in C(u)$ and $h(0)=0$, then
\[
              |h(z)|\leq\rho^{-1}\norm h\,|u(z)|\quad(z\in\D).
\]
Indeed, a violation at $z$ makes $x=u-u(z)h/h(z)$ a counterexample
to \eqref{eq:interior}. Applying this estimate to $h=x-x(0)u$ gives
\begin{equation}\label{eq:ratio}
 \sup_{z\in\D}\left|\frac{x(z)}{u(z)}\right|
 \leq\bigl(\norm{\delta_0}+
    \rho^{-1}(1+\norm{\delta_0}\norm u)\bigr)\norm x
       \qquad(x\in C(u)).
\end{equation}

For $|\zeta|=1$ put $u_\zeta=(1-\overline\zeta z)u\in F$.
For $T\in\mathcal A$, the quotient $(Tu_\zeta)/u$ tends to zero
radially at $\zeta$, since the multiplier symbol is bounded.
By \eqref{eq:ratio}, the same is true for $x/u$ whenever
$x\in C(u_\zeta)$. If $|\eta|=1$ and $\eta\ne\zeta$, the ratio
$u_\eta/u$ tends to $1-\overline\eta\zeta\ne0$ there. Thus
$u_\eta\notin C(u_\zeta)$. The map $\zeta\mapsto u_\zeta$ is
norm continuous. Restrict it to an embedded copy of $\Omega$
in the circle, for instance the exponential of a scaled ternary
Cantor set on an arc. No boundary values of $u$ are needed.

\subsection*{Splitting at the boundary}
Suppose now that \eqref{eq:interior} fails for every $u\in F$
and every $\rho>0$. Then for each $u\in F$ there are functions in
$C(u)$ arbitrarily close to $u$ that take value one at zero and
vanish somewhere in $\D$.

\begin{lem}\label{lem:split}
Under this last assumption, for every $u\in F$ and $r>0$ there
are $v,w\in F\cap C(u)$ with
\[
 \norm{v-u}<r,\qquad \norm{w-u}<r,\qquad
 v\notin C(w),\qquad w\notin C(v).
\]
\end{lem}

\begin{proof}
Choose $g\in C(u)$ with $g(0)=1$, an interior zero, and
$\norm{g-u}<r/12$. Use Lemma~\ref{lem:choose} in $C(u)$ starting
at $u$, with $a=0$, $c=1/2$, and $J(x)=\norm{x-g}$.
The resulting $w$ satisfies $\norm{w-g}\leq\norm{u-g}$, so
$\norm{w-u}<r/6$. Put $W=C(w)$. If $g\in W$, \eqref{eq:orbit}
at $y=g$ would imply $w=g$. Thus $g\notin W$, and $u\notin W$
by nesting.

Choose $h\in W$ with $h(0)=1$, an interior zero, and
$\norm{h-w}<r/6$. Then $\norm{h-u}<r/3$. We seek a second vector
outside $W$ whose orbit omits $h$. Since $W$ is closed and
$u-h\notin W$, Hahn--Banach supplies $\ell\in E^*$ vanishing on $W$
with $\ell(u-h)=1$. The bounded projection
\[
                 P x=x-\ell(x)(u-h)
\]
fixes $W$ and kills $u-h$. As $h\notin F$, we have
$d=\operatorname{dist}(h,F)>0$. Choose $k>0$ with
$(1+k)d>\norm{u-h}$ and set
\[
                 J(x)=\norm{x-h}+k\norm{P(x-h)} .
\]
This is also distance to $h$ in an equivalent norm, so the
starting bound and exclusion below could alternatively be obtained
from \cite[Theorem~24]{Xnew} on $C(u)$ with that norm.
Apply Lemma~\ref{lem:choose} in $C(u)$ again with the same starting
point, normalization and slope. This time it gives $v$ such that
\[
     \norm{v-h}\leq J(v)\leq J(u)=\norm{u-h}.
\]
Hence $\norm{v-u}<2r/3$. If $v\in W$, then $P(v-h)=v-h$ and
$J(v)\geq(1+k)d$, a contradiction. If $h\in C(v)$, then
\eqref{eq:orbit} at $h$ gives $\norm{v-h}\leq J(v)\leq\norm{h-v}/2$,
also impossible. Consequently $w\notin C(v)$, for otherwise
$h\in W\subseteq C(v)$.
\end{proof}

\subsection*{Passing to branches}
Start with any $u_\varnothing\in F$ and a closed ball of radius
one about it. At a finite binary word $s$, with center $u_s$ and
radius $r_s$, use Lemma~\ref{lem:split} with $r=r_s/4$. The two
children $u_{s0},u_{s1}$ belong to $F\cap C(u_s)$. Give each child
a positive radius less than $r_s/2$ and less than its distance from
the other child's closed orbit. Thus both closed balls lie in the
parent ball, and each misses the opposite orbit.

For $\alpha\in\Omega$ the centers along its branch converge, by
completeness and the uniform bound $2^{-n}$ on the radii at depth
$n$. Their limit $v_\alpha$ belongs to $F$ and to every closed
ball and every closed orbit along the branch. Indeed, all later
centers lie in each preceding orbit. Branches agreeing through
depth $n$ have limits at distance at most $2^{1-n}$, which gives
continuity. At the first split of distinct branches the limit on
one side misses the entire opposite orbit and hence the orbit of
the other limit. This proves $v_\alpha\notin C(v_\beta)$ whenever
$\alpha\ne\beta$.

\begin{proof}[Proof of Theorem~\ref{thm:cantor}]
Take $Y=C(v)$ from Proposition~\ref{prop:small}. Either of the two
constructions gives a continuous family in $F_0(Y)$ with the
required exclusions. Each $C(v_\alpha)$ is contained in $Y$, so it
inherits the evaluation bound and avoids $L$. Both orbits contain
$v_\alpha$ and lie strictly inside $A$. The proof of
Theorem~\ref{thm:division} and Lemma~\ref{lem:comm} give division in
the two respective orbits.
\end{proof}

\section{Consequences}\label{sec:consequences}

\subsection*{Subspaces inside subspaces}
The backward shift need not preserve an $S$-invariant subspace.
Theorem~\ref{thm:forward} allows us to work inside it and perform
division in the ambient space.

\begin{cor}\label{cor:chain}
Let $A$ be a closed $S$-invariant subspace of an admissible space $E$.
If $A$ contains a zero-free function, then for each $0\ne f\in A$
there is a zero-free $v\in A$ with $f\notin[v]_E$ such that $[v]_E$
has the division property. In particular $E$ contains an infinite
strictly decreasing sequence of nonzero singly generated closed
invariant subspaces with the division property.
\end{cor}

\begin{proof}
Give $A$ the inherited norm and apply Theorem~\ref{thm:forward} in
$A$. Closedness gives $[v]_A=[v]_E$, and the division argument in the
proof of Theorem~\ref{thm:division} applies in $E$. Starting at $E$,
iterate the construction inside each new subspace.
\end{proof}

\subsection*{Weighted Taylor coefficients}
For $1\leq p<\infty$ and positive numbers $\beta(n)$, let $H^p(\beta)$
consist of the series $h(z)=\sum_{n\geq0}c_n z^n$ with
$\norm h^p=\sum_{n\geq0}|c_n|^p\beta(n)^p<\infty$.

\begin{cor}\label{cor:hp}
Suppose
\[
 \liminf_{n\to\infty}\beta(n)^{1/n}\geq1,\qquad
 \sup_{n\geq0}\frac{\beta(n+1)}{\beta(n)}<\infty.
\]
Then for every nonzero $f\in H^p(\beta)$ there is a zero-free
$v\in H^p(\beta)$ with $f\notin[v]_{H^p(\beta)}$.
\end{cor}

\begin{proof}
The coefficient map $h\mapsto(c_n\beta(n))_{n\geq0}$ identifies the
space isometrically with $\ell^p$. For $0<r<1$ the estimate
\[
 \sum_{n\geq0}|c_n|r^n\leq\norm h\sum_{n\geq0}\frac{r^n}{\beta(n)}
\]
and the root test give the continuous analytic embedding.
The ratio bound gives boundedness of $S$ and the space contains $1$.
Apply Theorem~\ref{thm:forward}.
\end{proof}

This includes the Banach space case of the question following
\cite[Theorem~2.2]{H}, where $\liminf\beta(n)^{1/n}=\norm S=1$.
For $p=2$ and $\beta$ in the class $S^+$ of \cite[(2.1)--(2.2)]{EV},
Theorem~\ref{thm:division} also applies. Indeed, the norms of $S^n$
and $B^n$ are respectively the suprema over $k\geq0$ of
$\beta(k+n)/\beta(k)$ and $\beta(k)/\beta(k+n)$, whose $n$th roots
tend to one by definition. The construction in Corollary~\ref{cor:chain} gives
index one at every stage, since evaluation at zero is onto on each
$M=[v]_E$ and has kernel $zM$ by division.

\section*{Formalization and authorship}
The \href{https://github.com/x-jn/esterle-division-lean}{accompanying
Lean~4 development} proves Theorems~\ref{thm:cantor}--\ref{thm:forward}
and Proposition~\ref{prop:separation}, including the existence
statement of Esterle's question as a separate comparison target.
In the formal statements an element $x$ represents the function
$z\mapsto\mathrm{ev}_z(x)$ on $\D$. The continuous linear evaluations
separate points, the functions are analytic there, and for every
compact $K\subset\D$ a single constant bounds
$|\mathrm{ev}_z(x)|/\norm x$ for $z\in K$ and $x\ne0$.
These conditions express exactly a continuous linear injection
into $\Hol(\D)$. Evaluation maps off the disc can be set to zero.
The backward shift identity is multiplied by $z$, with the value
at zero forced by analyticity. The formal proof includes the metric
argument, the closedness of the normalized set, both alternatives
in Section~\ref{sec:incomparable} and the limiting construction. The comparison
of spectral conventions and the two corollaries in
Section~\ref{sec:consequences} are given here as mathematical arguments.

OpenAI Codex developed the proof, wrote the manuscript and Lean
formalization, and performed automated checks under Jianuo Xu's
direction. No independent human verification is claimed.
Copyright \copyright\ 2026 Jianuo Xu. The original work is licensed
under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{10}
\raggedright
\bibitem{ARS}
A.~Aleman, S.~Richter and C.~Sundberg,
\emph{The majorization function and the index of invariant subspaces
in the Bergman spaces}, J. Anal. Math. \textbf{86} (2002), 139--182.
\doi{10.1007/BF02786647}.

\bibitem{AG}
A.~Atzmon and G.~Godefroy,
\emph{An application of the smooth variational principle to the
existence of nontrivial invariant subspaces}, C. R. Acad. Sci.
Paris S\'er. I Math. \textbf{332} (2001), 151--156.
\doi{10.1016/S0764-4442(00)01803-6}.

\bibitem{AGK}
A.~Atzmon, G.~Godefroy and N.~J.~Kalton,
\emph{Invariant subspaces and the exponential map},
Positivity \textbf{8} (2004), 101--107.
\doi{10.1023/B:POST.0000042837.92132.73}.

\bibitem{BHV}
A.~Borichev, H.~Hedenmalm and A.~Volberg,
\emph{Large Bergman spaces: invertibility, cyclicity, and subspaces
of arbitrary index}, J. Funct. Anal. \textbf{207} (2004), no.~1,
111--160. \doi{10.1016/S0022-1236(03)00193-9}.

\bibitem{Ek}
I.~Ekeland, \emph{On the variational principle},
J. Math. Anal. Appl. \textbf{47} (1974), no.~2, 324--353.
\doi{10.1016/0022-247X(74)90025-0}.

\bibitem{E}
J.~Esterle, \emph{Do some nontrivial closed $z$-invariant subspaces
have the division property?}, \href{https://www.mathnet.ru/eng/aa1775}{Algebra i Analiz
\textbf{33} (2021), no.~4, 173--209}. English edition,
St. Petersburg Math. J. \textbf{33} (2022), no.~4, 711--738.
\doi{10.1090/spmj/1724}. \href{https://arxiv.org/abs/2005.02695}{arXiv:2005.02695}.

\bibitem{EV}
J.~Esterle and A.~Volberg, \emph{Asymptotically holomorphic functions and
translation invariant subspaces of weighted Hilbert spaces of sequences},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{35} (2002), no.~2, 185--230.
\doi{10.1016/S0012-9593(02)01088-1}.

\bibitem{H}
K.~Hedayatian, \emph{On cyclicity in the space $H^p(\beta)$},
Taiwanese J. Math. \textbf{8} (2004), no.~3, 429--442.
\doi{10.11650/twjm/1500407663}.

\bibitem{X}
J.~Xu, \emph{Every bilateral weighted shift has a nontrivial
hyperinvariant subspace}, \href{https://hexagonmath.org/2612.07899v2}{Hexagon
2612.07899v2} (25 December 2026).
\href{https://github.com/x-jn/bilateral-weighted-shifts-lean/tree/58991889ca801cfbd3086b07294e67808af701be}{Lean sources, revision \texttt{58991889ca80}}.

\bibitem{Xnew}
J.~Xu, \emph{Every bilateral weighted shift has a nontrivial
hyperinvariant subspace}, \href{https://hexagonmath.org/2612.07899v3}{Hexagon
2612.07899v3} (26 December 2026), \S9.
\href{https://github.com/x-jn/bilateral-weighted-shifts-lean/blob/0512ae241039258e794d3d81d8a33e1132fcabd2/paper/main.tex}{Source, revision \texttt{0512ae241039}}.
\end{thebibliography}
\end{document}